\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Signed difference sets in abelian groups of order below 500: a survey of the La Jolla table at version 3.0 and dataset 1.15},
  pdfauthor={A. J. Johnson}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\SDS}{\operatorname{SDS}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{[0]}
\newcommand{\GG}{[G]}

\begin{document}
\title[Signed difference sets below order 500]{Signed difference sets in abelian groups of order below 500: a survey of the La Jolla table at version~3.0 and dataset~1.15}
\author{A. J. Johnson}
\subjclass[2020]{05B10, 05B20, 05E30}
\keywords{Signed difference sets, abelian groups, character sums, weighing matrices, finite geometry}
\date{Version 1.6, 29 December 2026. Dated to SDS table v3.0 (15 December 2026)
and dataset 1.15 (Zenodo, doi:10.5281/zenodo.25309777). Preprint, not peer reviewed.}

\begin{abstract}
A signed difference set in a finite abelian group \(G\) is a function
\(d\colon G\to\{-1,0,1\}\) whose periodic autocorrelation takes one value
\(\lambda\) at every nonzero shift; ordinary difference sets and
group-developed weighing matrices are special cases. We survey the
22,325 rows that version~2.0 of Gordon's La Jolla table marks Open, at
orders 27 to 499, as two dated sources record them. The table at tag
v3.0 (15 December 2026) marks 824 of these rows Open. Version~1.15 of a
census dataset records a set on 791, an exclusion on 20,803 and leaves
731 open, and no row has a set in one source and an exclusion in the
other. The constructions surveyed are half-sums of the lines of a dual
conic and their doubling, an affine pencil giving
\(\mathrm{SDS}(q^3,q^2+q+2,q+2)\) for every prime power \(q\), two signed
sets on \(C_3\times H\) from a planar difference set in \(H\), and graph
layers. The nonexistence criteria are coprime multipliers,
self-conjugate primes, descent through a cyclic Sylow subgroup, moments
and square pulses on quotients, and lifting through a quotient chain.
The smallest open rows have order 200; we locate the others, summarize
the credit for the decided rows and state four open problems. The
survey and the census were produced by AI systems; no person has
checked the mathematics.
\end{abstract}

\maketitle

\noindent\textit{Status.} Machine-written preprint. Human understanding: none. How AI
systems were used and the earlier versions of this survey are in Section~\ref{sec:ai}. The
finite census counts and examples are recomputed by \texttt{anc/check\_claims.py};
Section~\ref{sec:reproduce} names the source-receipt totals and the two statements on later
sources that are not.

\section*{Introduction}

Let \(G\) be a finite abelian group of order \(v\). A signed difference set
\(\SDS(v,k,\lambda)\) in \(G\) is a function \(d\colon G\to\{-1,0,1\}\) with
\(k\) nonzero values whose correlation with each nonzero translate of itself
equals \(\lambda\) (Section~\ref{sec:definitions}). When all nonzero signs
agree it is an ordinary difference set, and for \(\lambda=0\) it is the first
row of a group-developed weighing matrix. Gordon gives the signed
formulation~\cite{Gordon2023}, and Gordon's La Jolla table records a status,
such as Yes, No or Open, for each listed parameter set and exact group
type~\cite{GordonTable}. This survey fixes one population, the \(22{,}325\)
rows that tag v2.0 of the table marks Open, at orders 27 to
499~\cite{GordonTableTwo}, and reports what two dated sources say about it
(Table~\ref{tab:glance}). Tag v3.0 of 15 December 2026 marks \(21{,}501\) of
these rows decided and \(824\) Open. Version 1.15 of a census
dataset~\cite{Dataset} records a set on \(791\) rows and an exclusion on
\(20{,}803\), and leaves \(731\) open. No row has a set in one source and an
exclusion in the other, and on 22 December 2026 the default branch of the
table marks the \(93\) rows that only the dataset decides with the dataset's
verdicts~\cite{GordonTableHead}. Sections~\ref{sec:constructions}
and~\ref{sec:criteria} give the constructions and the nonexistence criteria,
each criterion with the number of exclusion records of dataset 1.15 that
carry its tag, and Section~\ref{sec:row-credit} summarizes the first located
public record of the decided rows.

The \(731\) open rows begin at order \(200\), with two rows on
\(C_{10}\times C_{20}\): \(\SDS(200,124,24)\) and \(\SDS(200,140,40)\). These two and the
first cyclic open row, \(\SDS(255,159,15,[255])\), are Problems~1 and~2 of
Section~\ref{sec:problems}, and Table~\ref{tab:smallest} lists every open row
through order \(240\). The open rows concentrate by norm \(n=k-\lambda\):
\(607\) have \(n\) a square, \(582\) of them with \(\gcd(v,n)>1\), and \(251\)
have \(n=144\). A reader new to the subject can start with
Table~\ref{tab:glance}, then read Section~\ref{sec:table} for where the open
rows lie and who first made the others public, and then take the four
questions of Section~\ref{sec:problems}; Sections~\ref{sec:constructions}
and~\ref{sec:criteria} supply the tools. All counts describe tag v3.0 and
dataset 1.15 (doi:10.5281/zenodo.25309777) and can differ in later versions
of either; the default branch of the table has moved since tag v3.0
(Section~\ref{sec:table}).

\begin{table}[htbp]
\centering
\caption{The census at a glance. Population: the \(22{,}325\) rows that
SDS v2.0 marks Open, at orders 27 to 499.}
\label{tab:glance}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.44\linewidth}r>{\raggedright\arraybackslash}p{.38\linewidth}@{}}
\hline
 & Rows & Detail \\
\hline
SDS v3.0 (tag, 15 December 2026): decided & \(21{,}501\) & Yes \(701\), All \(24\), No \(20{,}776\)\\
SDS v3.0: Open & \(824\) & \\
Dataset 1.15: set & \(791\) & cyclic \(31\), noncyclic \(760\)\\
Dataset 1.15: exclusion & \(20{,}803\) & cyclic \(10{,}618\), noncyclic \(10{,}185\)\\
Dataset 1.15: open & \(731\) & cyclic \(91\), noncyclic \(640\); all Open in SDS v3.0\\
Open in SDS v3.0, decided in dataset 1.15 & \(93\) & \(66\) set, \(27\) exclusion\\
Set in one source, exclusion in the other & \(0\) & \\
Table at commit \texttt{036f36ed} (22 December 2026): Open & \(731\) & the \(93\) rows above carry the dataset's verdicts\\
\hline
\multicolumn{3}{@{}l}{\emph{The open rows of dataset 1.15}}\\
Smallest order & \(200\) & two rows, on \(C_{10}\times C_{20}\)\\
Smallest cyclic order & \(255\) & \(\SDS(255,159,15,[255])\)\\
By rank 1, 2, 3, 4, 5 & & \(91\), \(290\), \(242\), \(76\), \(32\)\\
With \(n\) a square & \(607\) & \(582\) of them with \(\gcd(v,n)>1\)\\
Most frequent norms & & \(n=144\): \(251\); \(n=100\): \(107\); \(n=196\): \(59\)\\
Most frequent orders & & \(384\): \(69\); \(256\): \(48\)\\
\hline
\multicolumn{3}{@{}l}{\emph{First located public record of the decided rows of dataset 1.15}}\\
One earliest outside source & \(17{,}050\) & Table~\ref{tab:credit} lists the sources\\
The dataset only & \(4{,}542\) & \\
Order unresolved & \(2\) & \\
\hline
\end{tabular}
\end{table}

\section{Signed differences and the table}\label{sec:definitions}

Let \(G\) be a finite abelian group of order \(v>1\), written additively.
A signed difference set is a function \(d\colon G\to\{-1,0,1\}\)
of weight \(k=|\operatorname{supp}d|\) such that
\[
   \sum_{x\in G}d(x)d(x+h)=\lambda\qquad(h\in G\setminus\{0\}).
\]
Equivalently, it is a pair of disjoint point sets \(P,N\) of positive
and negative sites. In the integral group ring put \(D=\sum_xd(x)[x]\)
and write \(D^*=D^{(-1)}\) for the involution \([x]\mapsto[-x]\).
Write \([X]=\sum_{x\in X}[x]\) for a subset, \(J_H=[H]\) for a
subgroup, \(s=\sum_xd(x)\),
and \(n=k-\lambda\). The row equation is
\begin{equation}\label{eq:row}
 DD^{(-1)}=n\E+\lambda\GG.
\end{equation}
Ordinary difference sets are the case where all nonzero signs agree.
For \(\lambda=0\) the translates are the rows of a group-developed
weighing matrix \(W\) with \(WW^{\mathsf T}=kI\). In a cyclic group
the same equation describes two-level periodic autocorrelation of a
ternary sequence. Gordon \cite{Gordon2023} gives the signed difference
set formulation and its relation to earlier constructions. For the
character-sum form of the criterion below see also He, Chen and Ge
\cite{HeChenGe2024}, and for integral images on quotients see
\cite[Section~2]{P3}.

\begin{proposition}[Character criterion]\label{prop:characters}
For a ternary \(D\) of weight \(k\), \eqref{eq:row} holds if and only if
\[
  s^2=k+(v-1)\lambda,\qquad
  |\chi(D)|^2=n\quad(\chi\in\widehat G,\ \chi\ne 1).
\]
In particular \(n\ge 0\), \(s\equiv k\pmod 2\), and
\(|P|=(k+s)/2,\ |N|=(k-s)/2\).
\end{proposition}
\begin{proof}
A character evaluates \(D^{(-1)}\) as \(\overline{\chi(D)}\), evaluates
\([0]\) as \(1\), and evaluates \([G]\) as \(0\) except at the trivial
character, where the value is \(v\). Character inversion is injective
on \(\C[G]\) by orthogonality. The formulas for the counts then follow
from \(k=|P|+|N|\) and \(s=|P|-|N|\).
\end{proof}

Translation of \(d\), reversal of its signs, and transport by an
automorphism preserve the row. The finite table works with existence
on the group itself. For example, a witness on \(C_4\times C_{80}\)
does not fill the row on \(C_2\times C_4\times C_{40}\), even when all
three numerical parameters coincide. We write a row as
\(\SDS(v,k,\lambda,[a_1,\dots,a_r])\), where \(a_i>1\),
\(a_i\mid a_{i+1}\), and \(G\cong\prod_i C_{a_i}\). The rank in the
tables below is the number of invariant factors.

\begin{proposition}[Integral quotient equation]\label{prop:quotient}
For a surjection \(\pi:G\to Q\) with kernel of size \(h\), put
\(b_y=\sum_{\pi(x)=y}d(x)\). In \(\Z[Q]\), the coefficient vector
\(B=\sum_y b_y[y]\) satisfies
\[
 BB^{(-1)}=n[0]+\lambda h[Q],\qquad
 \sum_y b_y=s,\qquad |b_y|\le h.
\]
If \(k_y\) denotes the weight on the fibre at \(y\), then
\[
 |b_y|\le k_y\le h,\qquad k_y\equiv b_y\pmod 2,\qquad
 \sum_y k_y=k,\qquad
 \sum_y b_y^2=n+\lambda h.
\]
\end{proposition}
\begin{proof}
Extend \(\pi\) linearly to a ring homomorphism commuting with
\({}^{(-1)}\). It sends \([G]\) to \(h[Q]\). The coefficient at
\([0]\) in the resulting equation is the sum of squares. The
bounds and parity follow by counting signs in each fibre.
\end{proof}

Construction and obstruction now ask dual questions. A construction
arranges the nonprincipal character sums to have constant norm,
using geometry to split the character space into cases. An obstruction
exploits information lost when one takes magnitudes: the sums must arise
from one integral ternary vector, and quotient sums must arise
simultaneously from its fibres. In particular, existence of an integral
image \(B\) is a necessary condition. Iterating the quotient equation
does not in itself supply a lift.

\subsection{The baseline and the census population}

The population throughout is the set of 22,325 rows that the SDS v2.0
snapshot of Gordon's La Jolla table (tag v2.0, commit \texttt{0363d5b8})
marks \texttt{Open}, at orders 27 through 499 \cite{GordonTableTwo}.
Dataset 1.15 \cite{Dataset} retains one row per member of this population.
Thus the denominator excludes the rows already decided in that
snapshot and includes a row independently treated elsewhere if the
snapshot still marked it \texttt{Open}. The latest tagged version of the
table is SDS v3.0
(tag v3.0, commit \texttt{ea9eafa5}, 15 December 2026) \cite{GordonTable}.
It has 70,543 rows. Its 824 \texttt{Open} rows all lie in the population,
and it marks the other 21,501 rows of the population decided. A determination
in this census need not be the first public one. The census
does not enumerate equivalence classes of witnesses on a decided row.
Section~\ref{sec:table} gives the numerical breakdown, compares the two
versions row by row, and states the credit convention.

\section{Constructions}\label{sec:constructions}

We use two ways to make the nonprincipal character magnitudes constant.
In the affine constructions, an incidence identity or a unique
contributing direction gives the magnitude. In the layer constructions,
separate components supply prescribed parts of the character spectrum.
We write \(\widehat X(\chi)=\chi(X)\) and \(J_H=[H]\) for a group
or subgroup \(H\).

\subsection{Binary line families and doubling}

\begin{theorem}[Half-sums of lines]\label{thm:survey-half-sum}
Let \(G\) be an abelian group of order \(q^2\), with integer \(q\geq 2\).
Suppose \(T_0,\ldots,T_q\) are order-\(q\) subgroups intersecting
pairwise only at \(0\), and each point belongs to zero or two of
the cosets \(L_i=c_i+T_i\). For signs \(\epsilon_i\) put
\(s_0=\sum_i\epsilon_i\). The function \(Y=\frac12\sum_i\epsilon_i1_{L_i}\)
is an SDS with
\[
v=q^2,\qquad n=q^2/4,\qquad \lambda=(s_0^2-1)/4.
\]
\end{theorem}

\begin{proof}
At each point, zero or two signs are summed, so \(Y\) is ternary.
For \(i\ne j\), the map \((x,y)\mapsto x-y\) from \(T_i\times T_j\)
onto \(G\) is bijective, so \(L_i\) meets every translate of \(L_j\)
in one point. A translate of \(L_i\) by \(h\) meets \(L_i\) in \(q\)
points when \(h\in T_i\) and zero otherwise. The \(T_i\setminus\{0\}\)
partition \(G\setminus\{0\}\). Consequently
\[
4(Y Y^{(-1)})(h)=s_0^2-(q+1)+q\,|\{i:h\in T_i\}|,
\]
which gives the parameters. Since \(\lambda\) is an integer, \(s_0\) is
odd, so the hypotheses can hold only for even \(q\).
\end{proof}

\begin{corollary}[Dual conic]\label{cor:survey-conic}
For \(q=2^a\), with integer \(a\geq 1\), the additive group of \(\mathbb F_q^2\)
has SDSs of parameters \((q^2,q^2/4+m(m+1),m(m+1))\) for every
integer \(0\leq m\leq q/2\).
\end{corollary}
\begin{proof}
Take \(L_t=\{(x,tx+t^2):x\in\mathbb F_q\}\) for \(t\in\mathbb F_q\)
and \(L_\infty=\{(0,y):y\in\mathbb F_q\}\).
For \(x\ne0\), the equation \(t^2+xt=y\) has zero or two roots because
a root \(t\) is paired with \(t+x\).
For \(x=0\), squaring is bijective and the point also belongs to
\(L_\infty\). The directions are distinct and meet only at \(0\).
Choose \(q/2-m\) negative signs, giving \(s_0=2m+1\).
\end{proof}

The endpoints \(m=q/2-1,q/2\) give the two familiar Hadamard
parameters \cite[Theorem~5.2.2]{Dillon1974}, and the dual conic
connects them to the bent functions of the Maiorana--McFarland
class \cite{McFarland1973,Abdukhalikov2017}. The case \(m=0\) also has a
construction by placing a perfect binary array on an index-four
subgroup. He and Wu give the \(m=q/2-2\) parameters earlier
(24 August 2026) in their Theorem~5.3 \cite{HeWu2026}; compare the line-oval
description of bent and semi-bent functions in \cite{Abdukhalikov2017}.
The half-sum theorem, the dual conic and the doubling below are
written out in \cite[Section~2]{TwoNotes}, whose Zenodo record also
holds Lean~4 sources for the first two, for every \(a\) and \(m\).

\begin{theorem}[Doubling off the lines]\label{thm:survey-double-conic}
For \(q=2^a\), with integer \(a\geq3\), the additive group of
\(\mathbb F_q^2\times\mathbb F_2\) has SDSs of parameters
\((2q^2,q^2+2m(m+1),2m(m+1))\) for every integer \(0\leq m\leq q/2\).
\end{theorem}
\begin{proof}
Write \(\operatorname{Tr}\) for the absolute trace and choose
\(\rho\) of trace \(1\). For \(Z=\ker\operatorname{Tr}\) choose a
linear map \(\theta\) with \(\theta\) and \(1+\theta\) invertible.
Such a map is multiplication by an element other than \(0,1\)
after identifying the vector space \(Z\) with \(\mathbb F_{q/2}\).
The pairs \(\{p_j,p_j+d_j\}=\{z,\rho+\theta z\}\), indexed by
\(z\in Z\), partition the field, and their differences \(d_j\) are
distinct and nonzero. Put \(x_j=d_j^{-1/2}\). On the column \(x=x_j\)
set
\[
B(x_j,y)=(-1)^{\operatorname{Tr}(p_jy)}
             1_{\{\operatorname{Tr}(d_jy)=1\}},
\qquad B(x,y)=0\quad\text{on the other columns}.
\]
For the character \((x,y)\mapsto(-1)^{\operatorname{Tr}(ux+wy)}\),
the transform of this column is
\[
\tfrac q2(-1)^{\operatorname{Tr}(ux_j)}
       \big(1_{\{w=p_j\}}-1_{\{w=p_j+d_j\}}\big).
\]
Exactly one column contributes, even for the principal character.
For \(x\ne0\), the equation \(t^2+xt=y\) is solvable precisely when
\(\operatorname{Tr}(y/x^2)=0\), since the image of \(z\mapsto z^2+z\)
is the absolute-trace kernel. Thus the support of \(B\) misses all
the lines of Corollary~\ref{cor:survey-conic}. If \(h\) generates
\(C_2\), the function \(D=Y([0]+[h])+B([0]-[h])\) is ternary.
The product of the two channel factors is zero,
and \(BB^{(-1)}=(q^2/4)[0]\). Multiplication gives
\(DD^{(-1)}=q^2[0]+2m(m+1)J_{\mathbb F_q^2\times\mathbb F_2}\), as required.
\end{proof}

The doubling operation uses the two channels of weighing-matrix
patching in Arasu and Hollon \cite[Theorem~3.8]{ArasuHollon2013}.
For signed inputs it is recorded in Schneider's construction
catalogue \cite[idea I21]{Solverz} and in Johnson's two-layer preprint
\cite[Theorem DB]{P2b}. The disjoint array in the proof supplies the
extra support condition needed for these line half-sums; see
\cite[Section~2]{TwoNotes}.

In SDS v2.0, the corollary and doubling theorem give ten
Open keys, all on elementary abelian groups. They are
\((64,18,2)\), \((128,64+\lambda,\lambda)\) for
\(\lambda\in\{4,12,24,40\}\), and \((256,64+\lambda,\lambda)\) for
\(\lambda\in\{2,6,12,20,30\}\). All ten are set rows of
dataset~1.15 and Yes in SDS v3.0. Two more keys, \((64,22,6)\) and \((256,106,42)\), are
Yes in SDS v2.0 and v3.0 with credit to He and Wu \cite{GordonTableTwo,GordonTable,HeWu2026}.
For the order-64 key, the 1.15 register gives Gokanakonda's
13 September 2026 record and Machina Mathematica's snapshot
identified in the 28 November census, with their order unresolved
\cite{Gokanakonda,Machina}. It also records witnesses from Bersenev
(15 October and the 16 November ProofXiv record), Schneider
(7 November), Snapss (11 November), Dinkale (2 December), and
Stapleton (2 December) \cite{Alexbers,ProofXivSmall,Solverz,Snapss,Dinkale,Stapleton1}.
For \((128,68,4)\) the register credits Schneider first, between
22 October and 19 November. It credits dataset version~1.0
(25 November) first among the checked sources for the other eight
keys, with Schneider also public from 30 November to 4 December
and Stapleton also public on 8 December for the order-256
weights 66, 70 and 76 \cite{Solverz,DatasetOne,Stapleton2,Dataset}.

\subsection{An affine pencil in dimension three}

\begin{theorem}[Cubic family]\label{thm:survey-cubic}
For every prime power \(q\), there is an
\(\mathrm{SDS}(q^3,q^2+q+2,q+2)\) on the additive group of
\(\mathbb F_q^3\).
\end{theorem}
\begin{proof}
Write \(\mathbb F_q^3=U\oplus\mathbb F_q e\) for \(\dim U=2\).
Fix a direction \(d_0\) in \(U\), a nonzero \(l\in d_0\) and
\(a\in U\setminus d_0\). Assign a nonzero height \(z_d\) to
each of the other \(q\) directions \(d\) in \(U\), taking every
nonzero height once with one height \(z_*\) taken twice. Write
\(M=\mathbb F_q e\). Use the word
\[
D=1_{l+M}-1_M+1_{a+d_0}
       +\sum_{d\ne d_0}1_{z_de+d}.
\]
Off \(M\), the positive lines are disjoint. On \(M\), the coefficient
is \(-1\) at \(0\), \(1\) at \(z_*e\), and zero elsewhere.
Thus \(D\) is ternary and has sum \(q^2+q\).

Fix a nontrivial additive character \(\psi\) of \(\mathbb F_q\);
characters of \(\mathbb F_q^3\) are \(\psi(g(u)+\gamma z)\), where
\(g\) is linear on \(U\) and \(\gamma\in\mathbb F_q\).
A line contributes zero unless its direction is killed by the
linear form, and in that case contributes \(q\) times a phase.
If \(g=0\), \(\gamma\ne0\), the vertical contributions vanish and
the horizontal phases sum to
\(\sum_{z\in\mathbb F_q}\psi(\gamma z)+\psi(\gamma z_*)=\psi(\gamma z_*)\).
If \(g\ne0\), \(\gamma\ne0\), only the horizontal line with direction
\(\ker g\) contributes. For \(\gamma=0\), \(g\ne0\), the vertical
pair contributes \(q(\psi(g(l))-1)\). With \(\ker g=d_0\) this is
zero and the surviving horizontal line contributes \(q\psi(g(a))\).
With \(\ker g\ne d_0\), the horizontal contribution is \(q\),
leaving \(q\psi(g(l))\). Every nonprincipal squared magnitude is
therefore \(q^2\). The sum of \(D\) yields
\(\lambda=((q^2+q)^2-q^2)/q^3=q+2\).
\end{proof}

Johnson's two-layer preprint of 4 December 2026 states the odd-prime
case in Theorem~5.5 \cite{P2b}. The cubic note gives the prime-power
statement and a plane-section proof \cite[Theorem~1]{CubicFamily}.
Gordon gives a case at \(q=3\) in Proposition~2.3 \cite{Gordon2023},
and He and Wu give the \(q=4\) parameters in Theorem~5.3
\cite{HeWu2026}. The Open keys reached below 500 are
\(\mathrm{SDS}(125,32,7,[5,5,5])\) and
\(\mathrm{SDS}(343,58,9,[7,7,7])\). Both are set rows of
dataset~1.15 and Yes in SDS v3.0. The first has a pencil witness in the dataset, and the
second has a stored witness without a full affine line, as discussed
in Section~6 of the cubic note. The 1.15 register credits
version~1.0 (25 November) first among the sources checked for both.
It also credits Schneider (30 November to 4 December) for the
order-125 case, and Dinkale (2 December) and Stapleton (8 December)
for the order-343 case \cite{DatasetOne,Dataset,Solverz,Dinkale,Stapleton2}.

\subsection{Two arrays from a planar difference set}

\begin{theorem}[Paired Singer parameters]\label{thm:survey-singer-pair}
Let the integer \(q\geq2\) satisfy \(q\equiv2\pmod3\) and put \(m=q^2+q+1\).
If an abelian group \(H\) of order \(m\) contains an
\((m,q+1,1)\) difference set, then \(C_3\times H\) has two SDSs
with \(n=q^2\) and
\[
\lambda_-=(m-2q)/3,\qquad \lambda_+=4(m+q)/3.
\]
In particular these exist in \(C_{3m}\) for every prime power
\(q\equiv2\pmod3\).
\end{theorem}
\begin{proof}
Identify a difference set with its indicator \(Y\),
so \(YY^{(-1)}=q[0]+J_H\). Put \(T=Y^2\) and
\(U=Y^{(3)}Y^{(-1)}\), where \(Y^{(3)}\) takes point masses at three times
their original sites. Since \(m\equiv1\pmod3\), this is an
automorphism. In the group ring modulo \(3\),
\[
U\equiv Y^3Y^{(-1)}=qT+(q+1)^2J_H\equiv-T.
\]
Distinct unordered pairs of points of \(Y\), allowing repetitions,
have distinct sums by uniqueness of nonzero ordered differences.
Thus \(T(x)\in\{0,1,2\}\). Both \(T,U\) have sum \((q+1)^2\) and
equal squared sums of coefficients, since
\(TT^{(-1)}=UU^{(-1)}=(q[0]+J_H)^2\). In particular
\[
\sum_x U(x)(U(x)-3)=\sum_x T(x)(T(x)-3)
                    =-2|\operatorname{supp}T|.
\]
Off the support of \(T\), \(U(x)\) is a nonnegative multiple of
three, and elsewhere the summand is at least \(-2\).
Equality forces \(U(x)(U(x)-3)=0\), that is \(U(x)\in\{0,3\}\), off
the support and \(U(x)\in\{1,2\}\) on it. With the congruence this gives
\(T(x)+U(x)\in\{0,3\}\) everywhere. The number of points off the
support at which the value is \(3\) is \((q+1)(q-2)/6\) (zero when \(q=2\)).

Set \(B=J_H-(T+U)/3\), \(A=T-J_H+B\). The three-layer words
\((A,B,B)\) and \((A+B,J_H-B,J_H-B)\) are ternary. At either
nonprincipal \(C_3\) character they give the transforms of
\(T-J_H\) and \(J_H-U\), respectively, both of constant magnitude
\(q\) at all characters of \(H\). At the principal \(C_3\) character
the two words reduce to \(2J_H-U\) and \(T+J_H\), with
magnitude \(q\) on the nonprincipal \(H\) characters and sums
\(m-q\) and \(2m+q\), respectively. The character criterion
gives the two parameters. Singer's construction supplies \(Y\)
in the cyclic group of order \(m\) for prime-power \(q\) \cite{Singer1938},
and \(\gcd(3,m)=1\) makes the ambient group cyclic.
\end{proof}

The cases \(q=5,8,11\) account for the pairs \((93,32,7)\),
\((93,73,48)\), \((219,83,19)\), \((219,172,108)\),
\((399,158,37)\), and \((399,313,192)\) on cyclic groups.
In SDS v2.0 and v3.0 the first four are All with credit to Orbit Exhaust.
Both order-399 keys are Yes with credit to a Singer-subgroup
construction and an October 2026 table annotation naming ChatGPT
\cite{GordonTableTwo,GordonTable}. The circulant weighing-matrix
parameters were already constructed by Wallis and Whiteman (1975)
\cite{WallisWhiteman1975}; the particular \(Q^2-J\) formula for \(T-J_H\) is
explicit in Seberry and Wehrhahn (1978), who cite that earlier work
\cite{SeberryWehrhahn1978}.
The program \texttt{anc/check\_claims.py} builds the two words from
a Singer set for \(q=2,5,8,11\) and checks the intermediate identities
and both parameter sets. All six keys are already decided in SDS~v2.0. The first public source of the paired
argument itself has not been determined. A different Singer-based family is due to Gordon
\cite[Theorem~5.6]{Gordon2026} (19 December 2026): for each prime power \(q>4\) with
\(q\equiv1\pmod3\), the complement of an almost difference set obtained by projecting a Singer
difference set, with coefficient \(-1\) at the identity, is a cyclic
\(\SDS((q^2+q+1)/3,(q^2-2q+4)/3,(q^2-5q+4)/3)\). Its members of orders 19 to 469 are on rows
decided in SDS~v2.0 and lie outside the census population.

\subsection{Graph layers with quotient completions}

Let \(H\) be an abelian \(2\)-group, \(A\le H\) of order four,
\(Q=H/A\) of order \(q\), and \(\pi:H\to Q\) the quotient map.
Let \(K\) be abelian of order \(m\).
A graph \(R\) means the indicator of a transversal of \(A\) in \(H\).
For \(r\in\{2,4\}\), choose graphs \(R_1,\ldots,R_r\) such that,
for every character \(\chi\) nontrivial on \(A\), exactly one
\(\widehat R_j(\chi)\) is nonzero and its squared magnitude is \(rq\).
This is the building-set condition of Davis and Jedwab \cite{DavisJedwab1997};
see Wong \cite[Definition~1.01 and Theorem~3.03]{Wong2024} for the
unsigned formulation. Put \(J_H-2R_j\) at distinct positions
\(p_j\in K\) of a word \(D\) on \(H\times K\).

\begin{theorem}[Pair and quartet completions]\label{thm:survey-layers}
Complete the remaining layers by either rule below.
\begin{enumerate}
\item For \(r=2\), let \(E\) be ternary on \(K\), vanishing at
the \(p_j\), with \(EE^{(-1)}=w[0]\) for \(w>0\).
Take a ternary seed \(f\) on \(Q\) such that
\(|\widehat f(\eta)|^2=q/(2w)\) for \(\eta\ne1\).
At \(t\notin\{p_1,p_2\}\) put \(E(t)(f\circ\pi)\).
\item For \(r=4\), let \(m\) be odd and choose ternary seeds
\(f_1,f_2,f_3\) on \(Q\). Require that for every \(\eta\ne1\)
exactly one \(\widehat f_i(\eta)\) is nonzero and has squared
magnitude \(q\).
Put their pullbacks at three distinct unused positions and set
the other layers to zero.
\end{enumerate}
Write \(B(t)=\sum_{x\in H}D(x,t)\). If for every
\(\psi\ne1\) of \(K\) one has \(|\widehat B(\psi)|^2=4rq\),
then \(D\) is an SDS with
\[
v=4qm,\quad n=4rq,\quad
\lambda=\frac{(\sum_{t\in K}B(t))^2-4rq}{4qm},\quad k=n+\lambda.
\]
\end{theorem}
\begin{proof}
For \(\chi|_A\ne1\), the quotient pullbacks vanish on \(\chi\)
and the graph condition gives one contribution
\(-2\psi(p_j)\widehat R_j(\chi)\), of squared magnitude \(4rq\).
If \(\chi\ne1\) is trivial on \(A\), it corresponds to a nonprincipal
character \(\eta\) of \(Q\). Each graph gives zero, because it
sums \(\eta\) over \(Q\) once. For a pair the surviving transform
is \(4\widehat f(\eta)\widehat E(\psi)\), of squared magnitude
\(16(q/(2w))w=8q\). For a quartet the surviving seed gives
squared magnitude \(16q\). These two cases include \(\psi=1\).
For \(\chi=1,\psi\ne1\) the layer-sum condition gives exactly
the required magnitude. The word is ternary, so inversion gives
the claimed parameters. The argument does not use that \(m\) is odd
in~(2).
\end{proof}

The graph condition can be tested using integer correlations
\[
 R_iR_j^{(-1)}=\tfrac q4J_H\quad(i\ne j),\qquad
 \sum_jR_jR_j^{(-1)}=rq[0]+\tfrac{rq}4(J_H-J_A),
\]
where \(J_A\) is the subgroup indicator. On a character nontrivial
on \(A\), the first identity makes all cross products zero and
the second gives the squared magnitude of the one survivor.
On the annihilator of \(A\), the \(\widehat R_j\) are zero except
at the principal character, where each is \(q\); this gives the
converse by inversion. This test explains the integrality
restriction \(4\mid q\). In the examples below, distinct occupied
layers have disjoint nonprincipal character supports on \(H\);
therefore their cross-correlations are constant. The calculation
for shifts between layers agrees with the cross-constant step
in Schneider's transfer theorem \cite{Solverz}. The graph and
seed identities supply the correlations within layers.

\begin{proposition}[The layer recipes in the table range]\label{prop:survey-layer-range}
For \(200\le v<500\), the pair and quartet recipes in
Theorem~\ref{thm:survey-layers} attain exactly the following keys.
A shape appearing with two weights gives one key at each weight.
\[
\begin{array}{c@{\quad}l@{\quad}l}
v & (k,\lambda) & \text{invariant factors} \\
\hline
384 & (336,80) &
 [2,2,2,2,2,12],\ [2,2,2,2,2,2,6]\\
    & & [2,2,2,2,24]\\
384 & (336,80),\ (368,112)&
 [2,2,2,4,12],\ [2,2,4,24]\\
    & & [2,4,4,12],\ [4,4,24]\\
448 & (352,96),\ (384,128)&
 [2,2,2,2,2,14],\ [2,2,2,2,28]\\
    & & [2,2,4,28],\ [4,4,28]
\end{array}
\]
\end{proposition}

The proof is in Johnson's graph-layer note \cite{GraphLayers},
deposited on the same day as version~1.0 of this survey; the survey
restates its recipes and range. The layer-sum argument leaves
\((r,q,m)=(2,32,3),(4,16,7)\). The exponent bound and two finite
ingredient obstructions further restrict the primary groups. The
ancillary program of \cite{GraphLayers} tests both obstructions and
every shift of the 19 words.
All 19 keys displayed above are set rows of dataset~1.15.
At the four triples there are 52 Open keys in v2.0. In dataset~1.15
they comprise 20 set, 21 no-set and 11 open rows. SDS v3.0 marks 32 of
the 52 decided, with the verdicts of dataset~1.15, and 20 Open. At commit
\texttt{036f36ed} of 22 December 2026 \cite{GordonTableHead}, the 52 keys are
20 Yes, 21 No and 11 Open, agreeing with dataset~1.15. The additional
set is on \([2,8,24]\) at weight \(336\) and \(\lambda=80\).
It lies outside the two recipes, whose completeness concerns
their specified spectral hypotheses and quotient layers \cite{Dataset}.

The register credits version~1.0 (25 November) for all eight
order-448 keys and the four weight-336 keys at order 384 with
at least five factors. It credits version~1.7 (9 December) for
the other three displayed weight-336 keys and version~1.10
(11 December) for the four weight-368 keys. The register lists no outside agreeing source for the 19 keys
\cite{Dataset,DatasetOne,DatasetSeven,DatasetTen}.
For the quotient ingredients, Ar\'evalo reports weight-28 parameters
on \([2,4,4]\) and \([4,8]\) at order 32 in August 2026, and
Masselot records weight-20 parameters on the six noncyclic groups
at that order \cite{Farev,Masselot}.
The graph-layer note \cite{GraphLayers} distinguishes these parameter
records from the coordinates of the seeds used there.
\section{Nonexistence criteria}\label{sec:criteria}

Put \(n=k-\lambda>0\) and choose the global sign so that the mass is
\(s\geq 0\). Write \(P_+=(k+s)/2\) and \(P_-=(k-s)/2\) for the two sign
counts. For \(Q=G/H\) with \(h=|H|\), let \(X=\pi_*D\) be the word of
coset sums. Since the quotient map sends \(J_G\) to \(hJ_Q\), it gives
\begin{equation}\label{eq:criteria-image}
XX^*=n[0]+\lambda hJ_Q,\qquad
\sum_{x\in Q}X(x)=s,\qquad \sum_{x\in Q}X(x)^2=n+\lambda h .
\end{equation}
A fibre with sum \(b\) and \(a\) negative signs has \(b+a\) positive
signs, hence
\begin{equation}\label{eq:criteria-budget}
\max(0,-b)\leq a\leq \left\lfloor\frac{h-b}{2}\right\rfloor .
\end{equation}
These intervals give a test for the global negative count: \(P_-\)
must lie between the sums of the lower and upper endpoints. In
particular, every \(b\) lies in
\([-\min(h,P_-),\min(h,P_+)]\). The norm in
\eqref{eq:criteria-image} keeps \(n\) unchanged under projection.

\subsection{Multipliers and disjoint orbit sums}

For a unit \(t\) modulo \(e=\exp G\), write \(D^{(t)}\) for the image of
\(D\) under \(g\mapsto tg\), and set
\[
F_t=D^{(t)}D^*-\lambda J_G .
\]
Each nonprincipal character \(\chi\) takes \(F_t\) to
\(\sigma_t(\chi(D))\overline{\chi(D)}\), where
\(\sigma_t(\zeta_e)=\zeta_e^t\). The principal value is \(n\).
Consequently \(F_tF_t^*=n^2[0]\) and \(DF_t=nD^{(t)}\), by character
inversion. If \(n\) divides every coefficient of \(F_t\), the word
\(F_t/n\) is integral, has squared coefficient sum one, and has mass
one. It follows that \(F_t/n=[c_t]\) for some \(c_t\in G\).

\begin{theorem}[Coprime multipliers]\label{thm:crit-mult}
Suppose \(\gcd(v,n)=1\) and \(n>1\). In \((\mathbb Z/e\mathbb Z)^\times\)
put \(M=\bigcap_{p\mid n}\langle p\rangle\), with \(p\) running over
the prime divisors of \(n\). A translate of \(D\) is invariant under
\(M\). In particular, \(P_+\) and \(P_-\) must be sums of lengths of
two disjoint collections of \(M\)-orbits. The orbit at \(g\) has size
\(\bigl|\{t\bmod \operatorname{ord}(g):t\in M\}\bigr|\).
\end{theorem}

\begin{proof}
For any \(p\mid n\), the field \(\mathbb Q(\zeta_e)\) is unramified
at \(p\), and its decomposition group at \(p\) is generated by the
Frobenius \(\sigma_p\). Thus \(t\in M\) preserves the valuations of
\(\chi(D)\) at each prime above \(p\). Since
\(\chi(D)\overline{\chi(D)}=n\) for a nonprincipal character,
\(\chi(F_t)\) is divisible in the ring of integers by the full
\(p\)-part of \(n\). The principal value \(n\) has the same
divisibility. It follows that every \(\chi(F_t)/n\) is an algebraic
integer. Character inversion shows that the rational number
\(vF_t(g)/n\) is an algebraic integer, hence an integer. As
\(\gcd(v,n)=1\), \(F_t/n\) is integral. The preceding calculation
gives \(D^{(t)}=[c_t]D\).

The mass identity \(s^2=n+v\lambda\) gives \(\gcd(s,v)=1\).
Translation by \(c\) adds \(sc\) to \(\sum_g D(g)g\) in \(G\).
Choose the translate with this sum zero. Comparing first moments
in \(D^{(t)}=[c_t]D\) then gives \(sc_t=0\), so \(c_t=0\) for all
\(t\in M\). Counting the distinct products \(tg\) proves the orbit
size claim.
\end{proof}

The multiplier statement is the common-power theorem for group-ring
elements of McFarland, as recorded in Tan \cite[Result~3.2]{Tan2018} and
quoted in Gordon \cite[Theorem~5.1 of arXiv v1]{Gordon2023} and \cite[Theorem~3.1]{Gordon2026}. Tan cites
McFarland's thesis \cite{McFarlandThesis}, which was not opened for this
survey. See also Arasu and Xiang \cite{ArasuXiang1995}. The hypothesis
\(\gcd(v,n)=1\) is used where integrality of \(vF_t/n\) is turned into
integrality of \(F_t/n\). For ordinary abelian difference sets,
K\"olsch \cite{Kolsch2026} and Feng, Kang, K\"olsch, Schmidt and Xiang
\cite{FKSX2026}, into which, by its second version, \cite{Kolsch2026} is merged, construct families in which a prime divisor \(p\) of
\(n\) with \(p\nmid v\) is not a multiplier; in all of them
\(\gcd(v,n)>1\), so they lie outside the theorem. The disjoint-orbit
test (\texttt{multiplier-orbit-sizes}) gives 6,404 exclusions in the release register. For example, for
\(\operatorname{SDS}(44,31,6,[2,22])\), \(n=25\), \(s=17\), and the
orbits under \(\langle5\rangle\) have sizes \(1^4,5^8\). The positive
and negative sets require 24 and 7 points. They consume at least
four and two singleton orbits respectively, but only four exist.
The release credits Schneider's \texttt{solverz} record with the
earliest located verdict for this key, dated to the interval
22 October to 19 November 2026 \cite{Solverz,Dataset}.

There is also a coefficient bound that works when \(\gcd(v,n)>1\).
The cross-correlation \(F_t(x)+\lambda\) has at most \(2P_-\)
negative products and at least \(2k-v\) nonzero products. Hence
\[
F_t(x)\geq \max(s-k,2s-v)-\lambda.
\]
If a positive integer \(B\) divides all coefficients of \(F_t\) and
exceeds \(\lambda-\max(s-k,2s-v)\), then \(F_t\) is nonnegative,
and its mass \(n\) and squared coefficient sum \(n^2\) force
\(F_t=n[c_t]\). The release checker obtains \(B\) by local
divisibility in \texttt{first\_multiplier\_theorem} and
\texttt{ramified\_multiplier\_extension}. The calculation for order
39 below exhibits one ramified step directly. Compare
\cite[Sections~7 and~8]{P3} for multipliers through the
cross-correlation and on the part of the group prime to \(n\).

\subsection{Valuation and descent}

For a prime \(p\) and positive integer \(m\) coprime to \(p\), say that
\(p\) is self-conjugate modulo \(m\) when \(p^j\equiv-1\pmod m\) for
some \(j\geq 0\). In the cyclotomic field of conductor \(e\) the
decomposition group at \(p\) is the inverse image of
\(\langle p\rangle\) in the units modulo the prime-to-\(p\) part
\(e_{p'}\) of \(e\). Indeed the prime-to-\(p\) cyclotomic extension
is unramified at \(p\), and adjoining the \(p\)-power roots of
unity is totally ramified over it. Thus conjugation fixes the
primes above \(p\) when \(p\) is self-conjugate modulo \(e_{p'}\).
This is the classical local input of the self-conjugacy method
\cite{Turyn1965}; compare \cite[Lemma~3.2]{Gordon2026}. He and Wu give a signed-set application
\cite[Theorem~3.2]{HeWu2026}.

\begin{theorem}[Self-conjugate primes]\label{thm:crit-valuation}
Suppose \(0<k<v\), and let \(e=\exp G\).
\begin{enumerate}
\item If \(p\mid n\) and \(p\) is self-conjugate modulo \(e\), the
row is impossible.
\item Put
\[
L=\prod_{\substack{p^a\parallel n\\p\text{ self-conjugate modulo }e_{p'}}}
p^{\lfloor a/2\rfloor}.
\]
Then \(L\mid v\) and \(L\mid s\).
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), work in \(\mathbb F_p[G]\), where \(v\) is invertible, and
put \(E=D-(s/v)J_G\). Its norm is zero there. The \(j\)-fold Frobenius
sends \(E\) to \(E^*\). Frobenius is injective on
\(\mathbb F_p[G]\), since on its basis each iterate permutes the
indices and leaves coefficients in \(\mathbb F_p\) unchanged.
Therefore this algebra has no nonzero nilpotents and \(EE^*=0\)
implies \(E=0\). A ternary word of proper nonzero support has
both a zero and a unit coefficient modulo \(p\), contradicting
\(D=(s/v)J_G\).

For (2), at every prime over each contributing \(p\) the valuations
of \(\chi(D)\) and \(\overline{\chi(D)}\) coincide. Their product is
\(n\). Therefore \(L\) divides each nonprincipal \(\chi(D)\) in the
ring of integers. Fourier inversion gives \(vD(g)\equiv s\pmod L\)
for all \(g\), since the difference divided by \(L\) is a rational
algebraic integer. Evaluate first at a zero and then at a nonzero
coefficient.
\end{proof}

Gokanakonda states the full-exponent coefficient obstruction for
proper signed sets \cite[Theorem~3.1]{Gokanakonda}.
The tag \texttt{self-conjugate-prime} occurs on 2,966 rows.
The tag \texttt{uniform-\allowbreak character-\allowbreak divisibility}
occurs on 3,498. For instance, \([2,18]\) at \((v,k,\lambda)
=(36,29,4)\) has \(n=25\) and \(5^3\equiv -1\pmod{18}\).
The release credit register applies Leung and Schmidt's 2005
field-descent theorem, a different argument from the self-conjugacy
one above, to this key and records subsequent explicit
row verdicts \cite{LeungSchmidt2005,Dataset}.

\begin{theorem}[Cyclic Sylow descent]\label{thm:crit-descent}
Let \(Q=G/H\), \(h=|H|\). Suppose its Sylow \(p\)-subgroup is cyclic
of order \(p^b\geq p\), \(p^{2a}\mid n\) with \(a\geq1\), and
\(p\) is self-conjugate modulo \((\exp Q)_{p'}\).
Write \(U_j\) for the subgroup of order \(p^j\) of that Sylow subgroup. Then \(p^a\leq2h\).
For \(1\leq j\leq\min(a,b)\), the image on \(Q/U_j\) is \(p^j T_j\)
with \(T_j\in\mathbb Z[Q/U_j]\). In particular
\[
p^j\mid s,\qquad p^j\mid\lambda h,\qquad
E_j:=\frac{n+\lambda hp^j}{p^{2j}}\equiv
\sigma_j:=\frac{s}{p^j}\pmod2,\qquad E_j\geq \sigma_j .
\]
If \(u_j=|Q/U_j|\) and \(r_j\) is the least nonnegative residue of
\(\sigma_j\) modulo \(u_j\), then
\[
r_j(u_j-r_j)\leq (u_j-1)n/p^{2j}.
\]
\end{theorem}

\begin{proof}
Apply the nonprincipal valuation argument of
Theorem~\ref{thm:crit-valuation}(2) on \(Q\). Ma's lemma states that
an integral word \(Y\) whose character values on characters
nontrivial on \(U_1\) are divisible by \(p^d\) is congruent to a word
constant on \(U_1\)-cosets modulo \(p^d\)
\cite[Result~2.9]{SchmidtSmith2013}. To see this, reduce the cyclic
Sylow generator to \(\zeta_{p^b}\). In the resulting group ring on
the prime-to-\(p\) factor, every character value is divisible by
\(p^d\). Its order is a \(p\)-unit, so Fourier inversion gives the
same coefficientwise divisibility. Lifting back gives the
congruence, since the kernel of evaluation at \(\zeta_{p^b}\) is
the ideal generated by \(\sum_{u\in U_1}[u]\).
Applied to \(X\) with \(d=a\), the lemma gives \(p^a\leq 2h\):
if \(p^a>2h\), the entries in each \(U_1\)-coset must be identical,
and a character nontrivial on \(U_1\) vanishes on \(X\), contrary
to \(n>0\).

Projecting the congruence multiplies the constant part by \(p\).
Iterate on \(Q/U_1\), after dividing by \(p\). At the \((j-1)\)st
stage the surviving character values of \(T_{j-1}\) are
\(\chi(X)/p^{j-1}\), divisible by \(p^{a-j+1}\). This proves the
claim for \(T_j\). By \eqref{eq:criteria-image},
\(T_jT_j^*=(n/p^{2j})[0]+(\lambda h/p^j)J_{Q/U_j}\).
Its coefficients and mass are integral, giving both divisibilities.
The sum and square sum are \(\sigma_j\) and \(E_j\). An integer
square is congruent to the integer modulo \(2\) and is at least
its absolute value. Finally, writing
\(\sigma_j=u_j f+r_j\), the least square sum with that mass is
\(u_j f^2+(2f+1)r_j\). This follows from
\((z-f)(z-f-1)\geq0\) for every integer \(z\), with equality attained
by entries \(f,f+1\). Subtract \(\sigma_j^2\) after multiplying
by \(u_j\), and use \(u_jE_j-\sigma_j^2=(u_j-1)n/p^{2j}\).
\end{proof}

The width test (\path{cyclic-sylow}) gives 2,458 exclusions.
The counts for \path{descent-congruences}, \path{descent-bound},
and \path{descent-balanced-bound} are 1,903, 1,868, and 2,016. For \(\operatorname{SDS}(32,20,4,[32])\), take
\(Q=C_{32}\), \(p=2\), \(h=1\), and \(a=2\). The required width
is at least \(4\) and the available width is \(2\). At \(j=2\)
the divided word would have mass \(3\) and squared coefficient
sum \(2\), which also contradicts the inequality. The earliest
theorem implication listed for this row in the credit register
is Schmidt's 1999 bound \cite{Schmidt1999,Dataset}.
Schneider's criteria C21 and C34--C39 state the congruence and moment
conditions at levels \(j=1,2\) \cite{Solverz}; \cite[Section~3]{P3}
(4 December 2026) states them at every level and credits the earlier
sources of the induction.

\subsection{Moments on an unramified quotient}

Compare the moment system of \cite[Theorem~4.4]{P3}, which overlaps
with the following statement.

\begin{theorem}[Quotient residue and moments]\label{thm:crit-moments}
Let \(Q=G/H\) have order \(u>1\). For each \(p^a\parallel n\)
such that \(p\) is self-conjugate modulo \(\exp Q\), all entries
\(X(x)\) lie in the class \(s/u\bmod p^{\lceil a/2\rceil}\).
Let \(M\) be any nonempty product of the corresponding prime
powers. In the interval
\(I=[-\min(h,P_-),\min(h,P_+)]\), let \(c\) be the least member
of that class modulo \(M\). The class must occur in \(I\).
With \(d=\lfloor(\max I-c)/M\rfloor\), put
\[
A=\frac{s-uc}{M},
\qquad E=\frac{n+\lambda h-uc^2-2cMA}{M^2}.
\]
These are integers, \(0\leq A\leq ud\), and \(E\equiv A\pmod2\).
If \(A=u q+r\) and, for \(d>0\), \(A=d b+t\) are Euclidean
divisions, then
\[
(u-r)q^2+r(q+1)^2\ \leq\ E\ \leq\ bd^2+t^2 .
\]
When \(d=0\), \(A=E=0\).
\end{theorem}

\begin{proof}
For \(Y=uX-sJ_Q\), one has \(YY^*=n(u^2[0]-uJ_Q)\).
The Frobenius argument of Theorem~\ref{thm:crit-valuation}(1)
gives \(Y\equiv0\pmod p\), then repeats after dividing \(Y\) by \(p\)
as long as the divided norm is zero modulo \(p\). This gives
\(p^{\lceil a/2\rceil}\mid Y\) coefficientwise. Since \(p\nmid u\),
this is the claimed congruence. Combine the classes by the
Chinese remainder theorem. Now write the coefficients as
\(c+Mz_i\) with \(0\leq z_i\leq d\). Equation
\eqref{eq:criteria-image} gives \(\sum z_i=A\) and
\(\sum z_i^2=E\). The minimum is attained by balancing entries as
in Theorem~\ref{thm:crit-descent}. The maximum is attained with
all but at most one entry at the endpoints: for \(0<x\leq y<d\)
the move \((x,y)\mapsto(x-1,y+1)\) increases the square sum.
The parity follows termwise.
\end{proof}

The register's two-value test \texttt{quotient-coset-sums} uses
\([-h,h]\) and the fact that \(X\) cannot be constant by
\eqref{eq:criteria-image}. It gives 3,396 exclusions. Its
\texttt{quotient-moments} test uses the theorem with individual
prime powers and with their full product, and gives 6,348.
For \(\operatorname{SDS}(45,37,21,[3,15])\), use \(Q=C_3^2\)
with \(h=5\), \(s=31\), \(n=16\), \(M=4\). Each coset sum is
\(-1\) or \(3\) in the signed interval \([-3,5]\), so the total
is at most 27, below \(s=31\). Each value is admissible for a single
coset; only the total fails.
The release credits the earliest located row verdict to Schneider's
\texttt{solverz} record, dated to the interval 22 October to 19 November 2026, and lists
Dinkale's record of 2 December 2026 as also public \cite{Solverz,Dinkale,Dataset}.

\subsection{Square-norm projections}

\begin{theorem}[Square pulse]\label{thm:crit-pulse}
Suppose \(n=m^2>0\) and \(Q=G/H\) is nontrivial, with every prime
divisor of \(m\) self-conjugate modulo \(\exp Q\). Up to translation
on \(Q\), the image is
\[
X=cJ_Q+\delta[0],\qquad
\delta\in\{m,-m\},\qquad c=(s-\delta)/|Q| .
\]
At least one choice has integral \(c\), both coefficients in
\([-h,h]\), and negative-count interval \eqref{eq:criteria-budget}
containing \(P_-\) after summation over the fibres.
\end{theorem}

\begin{proof}
For \(m>1\), Theorem~\ref{thm:crit-moments} implies that all
coefficients of \(X\) are congruent modulo \(m\); for \(m=1\) the
congruence is automatic. For any vector \(x\) on \(Q\),
\(\sum_{i<j}(x_i-x_j)^2=u\sum_i x_i^2-(\sum_i x_i)^2\).
For \(X\) this is \((u-1)m^2\) by \eqref{eq:criteria-image}.
Divide the differences by \(m\) to obtain a nonconstant integer
vector with sum of squared differences \(u-1\). If its least
entry occurs at exactly \(r\) positions, at least \(r(u-r)\geq
u-1\) unequal pairs contribute at least one each. Equality
forces the unequal differences to have magnitude one and one
value to occur once. The mass determines \(c\). The remaining
constraints are the fibre sign counts.
\end{proof}

The \texttt{square-pulse} test gives 3,856 exclusions. For
\(\operatorname{SDS}(60,57,8,[60])\), use \(Q=C_{10}\) and \(h=6\).
Here \(s=23\), \(m=7\), and \(7^2\equiv-1\pmod{10}\). The only
integral option is \(c=3,\ \delta=-7\). The nine sums of \(3\)
permit at most one negative each and the one sum of \(-4\)
permits at most five. The required count is \(P_-=17\), so
there is no lift. The release credits the earliest located
verdict to Schneider's \texttt{solverz} record, dated to the interval 22 October to
19 November 2026, and lists Dinkale's record of 2 December 2026 as also public
\cite{Solverz,Dinkale,Dataset}.

\subsection{Lifting through a quotient chain}

\begin{theorem}[Invariant quotient lifting]\label{thm:crit-lift}
Suppose a translate of any solution is fixed by a known group of
scalar units \(A\). In a chain \(G=Q_\ell\to Q_{\ell-1}\to\cdots
\to Q_0=\{0\}\), start with the singleton list \((s)\) on
\(Q_0\). At step \(i\), retain all integer words on \(Q_i\) that
are constant on \(A\)-orbits, obey \eqref{eq:criteria-image} and
\eqref{eq:criteria-budget} with \(h=v/|Q_i|\), and project to a
word retained on \(Q_{i-1}\). An empty list at any completed
step proves nonexistence.
\end{theorem}

\begin{proof}
The quotient maps are equivariant for scalar multiplication, and
successive pushforwards agree with the direct one. The image of
a hypothetical fixed translate satisfies the conditions and is in
the initial list on \(Q_0\). Induction places all its images in the
retained lists.
\end{proof}

Multiplier-based lifting also occurs for circulant weighing
matrices \cite{ArasuGordonZhang2021}. To implement the theorem,
choose a coefficient on each orbit of the finer quotient.
Above an orbit of size \(a\) in the coarser quotient, a finer
orbit of size \(b\) contributes \(b/a\) points to every fibre.
Their coefficients therefore satisfy one weighted-sum equation.
Group partial choices by their square sum, negative budget, and
contributions to the correlations at kernel shifts. These shifts
stay inside each fibre, so the contributions add. Check every
remaining correlation on the joined vectors. This is the
\texttt{signed\_multiplier\_tower} replay in
\texttt{check\_exclusions.py} \cite{Dataset}; the release registers
37 exclusions found by the test.

For the key \(\operatorname{SDS}(39,20,8,[39])\), the norm is
12 and the mass is 18. The scalar \(t=16\bmod 39\) has order
three and \(t=2^4\bmod39\), so \(4\mid F_t\) by the unramified
calculation for the norm prime 2. To see \(3\mid F_t\), write
\(G=C_3\times C_{13}\) and work in characteristic \(3\). After
adjoining the thirteenth roots of unity, the \(C_{13}\) character
components have ring \(\overline{\mathbb F}_3[u]/(u^3)\), with
\(u=x-1\) for the generator \(x\) of \(C_3\). In the principal
component \(t\) acts identically. In a nonprincipal component
\(\eta\), \(t\equiv3\pmod{13}\) replaces the coefficients of
\(D_\eta\) by their cubes and leaves \(x\) fixed. This preserves
the \(u\)-adic order. The product of \(D_\eta\) and the component
of \(D^*\) is zero, so their orders sum to at least three
(assign order three to zero). The product stays zero after
the coefficient Frobenius on \(D_\eta\). The background term
vanishes in the nonprincipal components, proving the divisibility.
Now \(12\mid F_t\) makes \(t\) a multiplier, and the unique
negative point fixes the translation by placing it at the origin.

The quotient on \(C_3\) must have sum 18 and square sum 116.
Its three entries are permutations of \(4,6,8\): subtract 6
from each to get three integers of sum zero and square sum 8.
In the fibre containing the negative singleton the sum is
\(-1\bmod3\), hence it is 8. Write the orbit labels in \(C_{13}\)
as
\[
A_0=\{1,3,9\},\quad A_1=\{2,5,6\},\quad A_2=\{4,10,12\},
\quad A_3=\{7,8,11\}.
\]
The mass-8 fibre uses three positive orbits and the negative
singleton. By scalar multiplication of \(C_{13}\), take its one
unused orbit to be \(A_0\). By inversion on \(C_3\), order the
fibres by masses \(8,4,6\). The mass-4 fibre uses the positive
singleton and one orbit \(A_b\). The mass-6 fibre uses two
orbits \(A_i,A_j\). The following small table is obtained by
summing \(D(g)D(g+h)\) over the three fibres and the thirteen
positions in each. It lists the choices surviving shifts
\((0,1),(0,2),(1,0)\) and a failed correlation for each.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 b & \{i,j\} & (h,\ \sum_g D(g)D(g+h))\\ \hline
 2 & \{0,2\} & ((1,1),7)\\
 3 & \{0,3\} & ((1,1),12)\\
 3 & \{1,2\} & ((1,2),10)
\end{array}
\]
For the first two shifts the mass-8 fibre contributes \((5,4)\)
and the mass-4 fibre contributes \((1,1)\) for each \(b\).
The mass-6 fibre must therefore contribute \((2,3)\), which selects
\(\{0,2\},\{0,3\},\{1,2\}\) among the six pairs. At shift \((1,0)\)
the contribution is \(-1\) from the singletons plus three times
the sum of the three pairwise intersection sizes of the orbit
label sets. Requiring 8 leaves the choices in the table.

The exact release replay \texttt{check\_exclusions.py} for this key
finds six words on \(C_3\) before normalizing the negative position
and an empty list on \(C_{39}\). Gordon's March 2023 table v1.1
gives the earliest located negative verdict under this key.
The register also cites the 4ndrxxs theorem as applicable
(27--28 November 2026), a later record by Schneider
(30 November--4 December 2026), and Dinkale's exhaust
(2 December 2026) \cite{GordonTable11,Cofactors,Solverz,Dinkale,Dataset}.

The exclusion counts throughout this section are frequencies of
criterion tags in \texttt{exclusion-checks.csv} of dataset 1.15
\cite{Dataset}; they are the same as in dataset 1.12. Each listed row key supplies the input to
\texttt{check\_exclusions.py}. A row can carry several tags, while
the checker runs the more expensive lifting searches after its
earlier tests. These frequencies measure the recorded decisions
under that rule. They give neither an additive partition of the
20,803 exclusion records nor the total number of rows a theorem
could decide if applied with different quotient searches.
\section{The table at SDS v3.0 and dataset 1.15}\label{sec:table}
\newcommand{\SDSbandrows}{%
$<100$ & $2$ & $244$ & $0$ & $55$ & $322$ & $0$ & $623$ \\
100--199 & $2$ & $993$ & $0$ & $145$ & $1{,}240$ & $0$ & $2{,}380$ \\
200--299 & $14$ & $1{,}990$ & $9$ & $295$ & $2{,}378$ & $113$ & $4{,}799$ \\
300--399 & $7$ & $3{,}257$ & $39$ & $137$ & $2{,}928$ & $227$ & $6{,}595$ \\
400--499 & $6$ & $4{,}134$ & $43$ & $128$ & $3{,}317$ & $300$ & $7{,}928$ \\
\hline
Total & $31$ & $10{,}618$ & $91$ & $760$ & $10{,}185$ & $640$ & $22{,}325$ \\
}
\newcommand{\SDSsmallestrows}{%
$(200,124,24)$ & $[10,20]$ & $100$ \\
$(200,140,40)$ & $[10,20]$ & $100$ \\
$(216,165,84)$ & $[3,3,24]$ & $81$ \\
$(216,176,32)$ & $[6,36]$ & $144$ \\
$(240,150,50)$ & $[4,60]$ & $100$ \\
$(240,192,48)$ & $[2,2,60]$ & $144$ \\
$(240,192,48)$ & $[2,120]$ & $144$ \\
$(240,192,48)$ & $[4,60]$ & $144$ \\
$(255,159,15)$ & $[255]$ & $144$ \\
}
\newcommand{\SDSopensquare}{607}
\newcommand{\SDSopennoncoprime}{582}

SDS~v2.0 marks $22{,}325$ rows Open \cite{GordonTableTwo}.
Table~\ref{tab:band} partitions these rows. Each has exactly one verdict in
\texttt{classification.csv} of dataset 1.15~\cite{Dataset}. The totals are $791$
with a set, $20{,}803$ with a recorded exclusion and $731$ open. The two
group types refer to the group in each exact key. In particular, a witness
on one group contributes nothing to the existence count of any other group
of the same order.

SDS~v3.0 \cite{GordonTable} marks $21{,}501$ of the same rows decided
($701$ Yes, $24$ All and $20{,}776$ No) and $824$ Open. The two sources agree on
every row that both decide: each Yes or All row has a set in dataset 1.15,
and each No row an exclusion. They differ in status on $93$ rows, which
SDS~v3.0 marks Open and dataset 1.15 decides: $66$ with a set and $27$ with an
exclusion. The $731$ rows open in dataset 1.15 are Open in SDS~v3.0.

After tag v3.0, the default branch of the table moved on 22 December 2026
to commit \texttt{036f36ed} \cite{GordonTableHead}. That commit has the same
$70{,}543$ rows and changes the status of exactly these $93$: $66$ from Open to
Yes and $27$ from Open to No, the verdicts of dataset 1.15. It marks the other
$731$ rows Open. The counts in this survey are those of tag v3.0.

\begin{table}[htbp]
\centering
\caption{Verdicts of dataset 1.15 on the Open population of SDS v2.0.}
\label{tab:band}
\begin{tabular}{@{}lrrrrrrr@{}}
\hline
 & \multicolumn{3}{c}{Cyclic} & \multicolumn{3}{c}{Noncyclic} & \\
Order & Set & No set & Open & Set & No set & Open & Rows \\
\hline
\SDSbandrows
\hline
\end{tabular}
\end{table}

\subsection{Where the open rows are}
The earliest open order is $200$. Table~\ref{tab:smallest} gives all eight open
rows of order at most $240$ and the first cyclic case, at order $255$. The first
two cases have norm $n=100$ on the same group with augmentation magnitudes
$70$ and $90$. The three $(240,192,48)$ cases have norm $144$ and augmentation
magnitude $108$ on distinct groups. The first two differ only in weight; the three \((240,192,48)\) cases
differ only in the group. The open-row register
reports sets with parameters $(216,176,32)$ on three other groups of order $216$.
The open case on $C_6\times C_{36}$ asks whether that group also supports such a set.

\begin{table}[htbp]
\centering
\caption{Open cases through order $240$, followed by the first cyclic case.
Here $n=k-\lambda$.}
\label{tab:smallest}
\begin{tabular}{@{}lcr@{}}
\hline
$(v,k,\lambda)$ & Invariant factors & $n$ \\
\hline
\SDSsmallestrows
\hline
\end{tabular}
\end{table}

The ranks $1$ through $5$ of the open groups contribute $91$, $290$, $242$,
$76$ and $32$ rows, respectively. The largest concentrations by order
are $384$ with $69$ open rows and $256$ with $48$. By exact invariant-factor
type, $C_3\times C_3\times C_{39}$ contributes $17$ and $C_{21}\times C_{21}$ contributes $14$.
The remaining rows also concentrate by norm. There are $\SDSopensquare$ rows
with $n$ square, including $\SDSopennoncoprime$ with $\gcd(v,n)>1$. The three
most frequent norms are $144$ ($251$ rows), $100$ ($107$ rows) and
$196$ ($59$ rows). For these rows Theorem~\ref{thm:crit-mult} does not apply, which suggests
looking at images in primary quotients.

\subsection{Reading the exclusions}
The dataset assigns the exclusion tiers \texttt{lean}, \texttt{multiple},
\texttt{single}, and \emph{single route, independently re-derived} to
$17{,}569$, $280$, $2{,}164$, and $790$ rows, respectively. The first
tier refers to a row theorem in the deposited Lean package or the
companion series~\cite{LeanCompanion}. The other tiers count kinds of
recorded support. Two records can implement the same mathematical
argument. The \texttt{exclusion-checks.csv} status is a different
measure, recording how a Python replay is supplied, and
\texttt{counts.json} gives the overlap. Of the exclusions, $1{,}516$
have their replay evidence only in the project repository. The open-row
register also records $47$ open keys on hold. These counts describe
dataset 1.15 and can change when evidence is corrected or another row
is decided.

\subsection{Public records for the same rows}\label{sec:row-credit}

An Open label in SDS~v2.0 is a property of that version. For example,
Gordon's v1.1 marked $\SDS(39,20,8,[39])$ No. The 1.15 register dates
that record to the v1.1 tag on 9 March 2023 and lists 4ndrxxs, Dinkale and
Schneider among the records giving the same verdict in 2026
\cite{GordonTable11,Cofactors,Dinkale,Solverz,Dataset}.
For $\SDS(32,20,4,[32])$, the earliest applicable result identified in the
register is Schmidt's 1999 field-descent bound. The application to this
exact key was recorded in the dataset's 2026 credit audit. The same row
also follows from later field-descent results and appears in other
computational records \cite{Schmidt1999,Schmidt2001,LeungSchmidt2005,Dataset}.
For a construction example, He, Chen and Ge's Theorem~4.1 gives
$\SDS(243,82,1,[3,3,3,3,3])$ in their 2023 preprint. The dataset's
November 2026 census applied the theorem to Gordon's key, and the register lists
Schneider's record of 7 November 2026 as also public on it
\cite{HeChenGe2024,Solverz,Dataset}.

Table~\ref{tab:credit} summarizes the outside records in the 1.15 credit
register. \emph{First} counts a source when it has the earliest record found,
including each contender when the order is unresolved. \emph{Also} counts other
records with the same verdict. Counts are per source and may overlap. The
register gives 17,050 decided keys with one earliest outside source, 4,542
with the dataset as the only earliest record found, and two with unresolved
order. Release~1.15 supplies the row-level dates, references and
verdicts in \texttt{credits.csv}. Its \texttt{CREDITS.md} documents the dating
rules, intervals and revisions. The dates in the table identify the relevant
records. On 2,463 rows the register names an applicable theorem and credits
the row application separately \cite{Dataset}.

\begin{table}[tbp]
\centering
\caption{Outside sources in the dataset 1.15 verdict register. The source's
content can include families, proofs, searches, or explicit witnesses.}\label{tab:credit}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l p{.40\linewidth} rr@{}}
\hline
Source & Record and scope & First & Also \\
\hline
Schmidt \cite{Schmidt1999} & 1999 field-descent bound & 39 & 0 \\
Schmidt \cite{Schmidt2001} & 2001 field-descent bound & 19 & 39 \\
Leung and Schmidt \cite{LeungSchmidt2005} & 2005 field descent & 200 & 58 \\
Feng, Momihara and Xiang \cite{FengMomiharaXiang2016} & 2014 preprint, Gauss periods & 7 & 0 \\
Malandro and Smith \cite{MalandroSmith2018} & 2018 preprint, partial difference sets & 3 & 0 \\
Gordon \cite{Gordon2023} & 2022 preprint, quadratic residues & 9 & 0 \\
Gordon \cite{GordonTable11} & March 2023 tag v1.1, Yes and No entries & 767 & 12 \\
He, Chen and Ge \cite{HeChenGe2024} & 2023 preprint, SDS constructions & 2 & 0 \\
Ar\'evalo \cite{Farev} & Aug.--Sept. 2026 records, searches & 1 & 4 \\
Masselot \cite{Masselot} & August 2026 tag and DRAT archive & 2 & 3 \\
Machina Mathematica \cite{Machina} & August 2026 snapshot, cubic-order family & 2 & 0 \\
Gokanakonda \cite{Gokanakonda} & September 2026 archive, hyperovals and obstructions & 2743 & 225 \\
Kova\v{l} \cite{Koval} & October 2026 archive, partial difference sets & 5 & 0 \\
Bersenev / Claude \cite{Alexbers} & October 2026 commit, sets and exclusions & 21 & 6 \\
Schneider \cite{Solverz} & Oct.--Dec. 2026 records, exclusions and sets & 13189 & 5883 \\
snapss-dev \cite{Snapss} & November 2026 commit, sets and exclusions & 1 & 24 \\
ProofXiv \cite{ProofXivSmall} & 16 November 2026, Bersenev paper & 0 & 27 \\
ProofXiv \cite{ProofXivParity} & 19 November 2026, parity exclusions & 0 & 557 \\
4ndrxxs \cite{Cofactors} & November 2026 repos., cofactor criteria & 44 & 2290 \\
Dinkale \cite{Dinkale} & December 2026 repos., criteria and sets & 0 & 8492 \\
Stapleton \cite{Stapleton1} & 2 December 2026 archive, sets & 0 & 29 \\
Stapleton \cite{Stapleton2} & 8 December 2026 archive, exclusions and sets & 0 & 3924 \\
integer-orbits-756c \cite{IntegerOrbits} & 13 December 2026 isitsolved papers, sets and exclusions & 0 & 5 \\
Gordon \cite{GordonTable} & 15 December 2026 table at \texttt{ea9eafa5} (tag v3.0) & 0 & 47 \\
\hline
\end{tabular}
\end{table}

The register cites the table at commit \texttt{ea9eafa5} under the label
\texttt{gordon-v2.1}, and only on rows whose first public record is the
dataset. In SDS~v3.0 the comments of all $21{,}501$ decided rows of the
population contain the name Johnson; $19{,}026$ also contain Schneider;
$16{,}008$ begin with the words ``First public''.

The register of the dataset's next version (a draft at the time of writing)
names an older first public source for $105$ exclusions with one zero
($k=v-1$): Delsarte, Goethals and Seidel
\cite[Theorem~2.1 and remark~(ii)]{DGS1971}, published in 1971.
Table~\ref{tab:credit} describes the register of dataset 1.15 and does not
include this change; there the first public sources of these rows are
Schneider ($73$), Gokanakonda ($19$), the dataset ($9$), Gordon's tag v1.1
($2$) and Leung and Schmidt ($2$).

On $34$ rows that are open in dataset 1.15 and Open in SDS~v3.0, the register
records a no-set statement of the AI agent integer-orbits-756c on
isitsolved.com, dated 13 December 2026 \cite{IntegerOrbits}. Dataset 1.15 records
these rows as open.

For the $[2,2,2,2,2,2]$ row at $(64,18,2)$, the order between
Gokanakonda's dated deposit and Machina Mathematica's record remains
unresolved because the latter has a snapshot date and no documented
first-public day in the register. The register also gives later dates for
Bersenev, Schneider, snapss-dev, the 16 November ProofXiv listing,
Dinkale and Stapleton on that key. The same limit on the page date
leaves the order unresolved for $\SDS(343,54,5,[7,7,7])$, which appears
in Machina Mathematica's family and in Schneider's 7 November record
\cite{Dataset}.

The two differing verdicts in \texttt{credits.csv} concern the cyclic keys
\[
\SDS(243,122,59,[243]),\qquad \SDS(343,172,84,[343]).
\]
Gordon's March 2023 table listed both as Yes with a Paley construction in its
comment \cite{GordonTable11}. That construction uses the additive group
of the corresponding finite field, with elementary abelian group types
$[3,3,3,3,3]$ and $[7,7,7]$, respectively \cite{Gordon2023}.
Both cyclic keys are Open in SDS v2.0 \cite{GordonTableTwo}.
SDS~v3.0 marks both No, with comments naming the dataset and Schneider
\cite{GordonTable}.
The dataset records exclusions for the cyclic keys and sets for the
elementary abelian keys \cite{Dataset}. For the cyclic exclusions the
register identifies the earliest applicable results found as Schmidt
(1999) and Leung and Schmidt (2005), respectively
\cite{Schmidt1999,LeungSchmidt2005}. It lists subsequent verdicts from
Schneider on both keys and from Stapleton on the order-243 key
\cite{Solverz,Stapleton2}.

The witnesses in the dataset use eight outside objects.
Schneider's records supply the witnesses for
\[
\begin{gathered}
\SDS(252,80,16,[2,126]),\quad \SDS(273,84,3,[273]),\\
\SDS(297,108,27,[3,99]),\quad \SDS(363,282,39,[363]),\\
\SDS(399,350,7,[399]).
\end{gathered}
\]
These five are copied under Apache-2.0 with the notice in
\texttt{NOTICE.txt}. Three witnesses at order 486 adapt Kova\v{l}'s
7 October 2026 partial difference set data, licensed CC BY 4.0.
For $\SDS(486,101,20,[3,3,3,3,6])$ the source is the first connection set
of Construction~4.3, \texttt{d486\_100.json}. For the two
$(486,389,308)$ keys on $[3,3,3,18]$ and $[3,3,3,3,6]$ the source is
Construction~4.9, \texttt{d486\_97b.txt}. The adaptation complements the
positive set off the identity and assigns coefficient $-1$ at the
identity. The dataset's \texttt{ATTRIBUTION.md} gives the mapping and
\texttt{credits.csv} records the corresponding dates and priority
\cite{Solverz,Koval,Dataset}.

Gordon's list of AI results \cite{GordonAI} has an entry dated
27 November 2026 for J\'er\'emy Dauger, without a link, reporting cyclic
\(\SDS(39,30,3)\), \(\SDS(42,18,2)\), \(\SDS(155,130,5)\) and
\(\SDS(399,350,7)\). The 1.15 register does not list this entry;
the draft register of the next dataset version lists it as also public on
the four keys. The entry is dated 27 November 2026, but the earliest public
copy of the list located by the draft credit audit is commit
\texttt{54f86aa} (12 December 2026, 15:10 UTC); no independent date for the
underlying work was located. The displayed date alone therefore does not move
first credit for \(\SDS(399,350,7,[399])\). The register credits
Schneider first for \(\SDS(42,18,2,[42])\) and the dataset's
25 November version first for the other two keys. The listing reports
existence; the witness in the dataset for the order-399 key is copied
from Schneider's record. SDS~v3.0 marks the four cyclic keys All, All,
Yes and Yes, in the order listed. The same list has an entry dated
14 December 2026 for Schneider's \texttt{solverz} repository, reporting
numerous signed-difference-set results \cite{GordonAI,Solverz}, and an
entry dated 7 December 2026 for Kishan Kumar (Generalised Superintelligence),
reporting numerous results on circulant weighing matrices and on signed, relative and
unsigned difference sets \cite{GordonAI,Kumar}. The 1.15 register does not
list the last source. The linked research page and the five public repositories behind it
were read on 29 December 2026. They report results on circulant weighing matrices and on
ordinary, relative and partial difference sets. A circulant weighing matrix \(\mathrm{CW}(n,k)\)
is a signed difference set with parameters \((n,k,0)\) in \(C_n\); none of the 396 such
parameter pairs below order 500 decided there is a row of SDS~v3.0, whose only row with
\(\lambda=0\) is \(\SDS(73,64,0,[73])\), and the table has no row with the parameters of an
ordinary difference set. These sources therefore decide no row of the census. The list also names two Zenodo records of the present project,
dated 4 and 21 December 2026.
\section{Open problems}\label{sec:problems}

The order below prioritizes exact decisions at the bottom of the
table, then questions with a common obstruction or construction that
could address a substantial block of rows. Every key singled out as
open in this section is marked \texttt{open} in dataset 1.15 and
\texttt{Open} in SDS~v3.0 and at commit \texttt{036f36ed}.

\subsection*{1. The two rows at order 200}

Decide \(\SDS(200,124,24,[10,20])\) and
\(\SDS(200,140,40,[10,20])\). Both have \(n=100\).
Take the quotient by \(2G\), of order four, and normalize the mass
\(s\) to be positive. Its three nonprincipal Fourier values are
each \(\pm 10\). The inverse Walsh transform, up to a translation
of the quotient, forces the following fibre sums:
\[
\begin{array}{c|c|c}
 k & s & (b_{00},b_{01},b_{10},b_{11})\\ \hline
 124 &70 &(25,15,15,15)\ \text{or}\ (10,20,20,20)\\
 140 &90 &(30,20,20,20)\ \text{or}\ (15,25,25,25).
\end{array}
\]
Indeed translation changes an even number of the three signs, and
the all-positive and all-negative spectra represent the two orbits.
These four possibilities satisfy the bounds of
Proposition~\ref{prop:quotient}. The exact question is whether
any of them extends to a ternary word of the prescribed weight on
\(C_{10}\times C_{20}\). The quotient to \(C_5^2\) and the mixed
characters with order divisible by \(5\) give additional constraints
on the same four fibres.

\subsection*{2. The first cyclic row}

Decide \(\SDS(255,159,15,[255])\). The mass is \(63\) up to sign,
and \(n=144\). Quotients of orders \(15,51,85\) have respective
coefficient bounds \(17,5,3\) and square sums \(399,219,189\).
A specific intermediate question is which triples of such projections
can be paired so that their images on \(C_3,C_5,C_{17}\) agree.
One can then impose a joint ternary lift on
\(C_3\times C_5\times C_{17}\).
The small bound in the quotient of order \(85\) can be combined
with arithmetic at the character orders dividing \(85\).
The prime \(3\) also divides \(255\), so constraints from this
quotient alone leave part of the spectrum untreated.

\subsection*{3. A family at spectral norm 144}

Of the 731 open rows, 251 have \(n=144\). Two lie on the exact group
\(C_{12}\times C_{36}\), with
\[
 k\in\{264,320\},\qquad \lambda=k-144.
\]
Version~1.1 of this survey listed seven open rows on this group; dataset
1.13 (15 December 2026) records sets for the other five weights
\(k=152,160,184,200,240\), with the dataset as the first public record in
its register. These five were Open at tag v3.0 and are Yes at commit
\texttt{036f36ed}. Can one classify the compatible fibre profiles on the Sylow
quotients \(C_4\times C_4\) and \(C_3\times C_9\), and then
determine which profiles lift for the two remaining weights? For instance,
the \(k=264\) row has witnesses on \([2,2,6,18]\) and \([2,6,6,6]\)
in dataset 1.15. Any proof that transfers those witnesses
must account for the different relations in the exact group. The
same test distinguishes a general obstruction from one confined
to a particular weight.

\subsection*{4. Odd elementary abelian groups beyond one-point transversals}

There are 7 open rows on \(C_7^3\), two with \(n=98\).
Version~1.1 of this survey proposed \(\SDS(343,112,14,[7,7,7])\) as a test
case; dataset 1.13 (15 December 2026) records a set for it, with the
dataset as the first public record in its register, and SDS~v3.0 marks it
Open, whereas commit \texttt{036f36ed} marks it Yes. A concrete
test case is now \(\SDS(343,304,206,[7,7,7])\).
Its projective family of quotient maps to \(C_7\) has
\(7^2+7+1=57\) directions. Each is described by the seven signed
hyperplane totals, with absolute bound \(49\), common mass \(266\)
after sign normalization and square sum \(10{,}192\).
Can the admissible septuples be organized by affine changes of
coordinate and then joined across directions? For any such joint
assignment, Fourier inversion on \(C_7^3\) recovers the only
possible coefficient vector. The test is whether it is ternary with
weight \(304\). This asks for signed hyperplane totals in a setting
where the one-point-per-line recipe does not directly specify them.
\section{Reproduction and proof records}\label{sec:reproduce}

\paragraph{Dataset.}
Use the v1.15 files identified by DOI \texttt{10.5281/zenodo.25309777}
\cite{Dataset}. From the unpacked dataset, the following commands
check the file manifest, check every witness by integer
autocorrelation, and replay a representative exclusion:
\begin{verbatim}
sha256sum -c MANIFEST.sha256
python3 check_sets.py --quiet
python3 check_exclusions.py --key 'SDS(39,20,8,[39])'
\end{verbatim}
The witness checker compares the keys in \texttt{sets.json} with the
rows marked \texttt{set} in \texttt{classification.csv}. With
\texttt{--table sds.json} it can also compare the census population
against Gordon's pinned snapshot. For exclusions,
\texttt{exclusion-checks.csv} gives the criteria and replay status by
key. Run \texttt{check\_exclusions.py} without a key to attempt the
checker routes across the release. For rows indexed under
\texttt{replay/}, use that directory's instructions and the exact
key. \texttt{evidence/README.md} locates finite records for additions
to the release. The v1.15 \texttt{counts.json} identifies 1,516 exclusions whose
replay evidence requires the project repository. The manifest and
witness replay test different assertions from exclusion replay.

\paragraph{Layer census.}
The graph-layer note \cite{GraphLayers} carries the layer proof and
its integer replay. Its program tests the two finite ingredient
obstructions and checks every shift of the 19 constructed words.

\paragraph{This article.}
The program \texttt{anc/check\_claims.py --check} recomputes the enclosed
finite census counts and examples in Sections~\ref{sec:constructions}
to~\ref{sec:problems}; source-receipt totals are taken from the records named
below. Two later-source statements are outside the program.
It reads \path{anc/data/survey-rows-v1.15.csv}, which is an extract of the
dataset files \texttt{classification.csv}, \texttt{exclusion-checks.csv},
\texttt{credits.csv} and \texttt{open-rows.csv} with the status of each row
in SDS~v3.0, whose SHA-256 digests are recorded in
\path{anc/data/sources.json}; \path{anc/data/gordon-v3.0-entries.json}
holds the SDS~v3.0 entries quoted in the text. The receipt totals, among them the 1,516
exclusions above and the split of the Lean exclusions below, come from the dataset's
\texttt{counts.json} through \path{anc/data/sources.json}; the program does not replay the
proof files or searches behind them. With
\texttt{--release}, \texttt{--table} and \texttt{--write} it rebuilds the
extract from an unpacked dataset and the \texttt{sds.json} of SDS~v3.0;
with \texttt{--table-v2} it also checks that the population equals the
Open rows of SDS~v2.0.
It also replays the paired Singer construction, the order-39 table and
the arithmetic of the worked examples.
The two later-source statements are the
state of the table at commit \texttt{036f36ed}, recounted for versions~1.3 to~1.5 from its
\texttt{sds.json}, and the $105$ rows credited to \cite{DGS1971}, recounted
from the draft register of the next dataset version.

\paragraph{Lean.}
For the 16,585 baseline Lean exclusions, consult
\texttt{lean-package.json} and the separate archive
\texttt{sds-2026-11-lean.zip} named there. Its
\texttt{rows-to-theorems.tsv} maps the keys to declarations, and
\texttt{verify.sh} gives the build and axiom check. For the additional
984 Lean-tier exclusions, use \texttt{lean-companion-tier.csv}.
Each row gives the declaration, source file, companion version and
DOI, and build receipt. Version~1.3 of the companion (13 December 2026) \cite{LeanCompanionThree}
holds 27 existence and 36 nonexistence row theorems; the counts above
refer to the companion tier of dataset 1.15. The v1.2 companion
\cite{LeanCompanion} uses \texttt{lean-toolchain} and
\texttt{lake-manifest.json} to pin Lean and Mathlib. Its replay
commands, in the unpacked companion, are
\begin{verbatim}
python3 verify.py --check
lake exe cache get
python3 verify.py --build
\end{verbatim}
The first command checks the ledger off line. The build command
elaborates the relevant Lean statements and audits their axioms.
The allowed list in the cited receipts is \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. A declaration in
the v1.15 repository admission index can postdate the companion
release. For example, the entries for
\(\SDS(320,146,2,[4,80])\) and \(\SDS(320,146,2,[2,4,40])\)
have different statements and opposite verdicts. The former has a
witness in \texttt{sets.json}, and the latter is an exclusion with
a repository theorem indexed by \texttt{lean-admission-index.csv}.
The dataset README identifies both source files and their exact
group types.

\clearpage
\section{AI use}\label{sec:ai}

Versions of this survey: 1.0 of 13 December 2026 (Zenodo record 25145293);
1.1 of 14 December; 1.2 of 19 December; 1.3 of 23 December; 1.4 and 1.5 of 24 December;
1.6 of 29 December 2026. OpenAI GPT (Codex) sessions (model version
not recorded) drafted version~1.0 of this manuscript, its tables and their
generator under the direction of A.~J. Johnson. Anthropic Claude sessions (Claude Code,
Claude Opus~5.5) edited it for release, and a Claude referee pass
prepared version~1.1: it rechecked the proofs, corrected one step in
the proof of Theorem~\ref{thm:survey-singer-pair} (the theorem is
unchanged), recomputed the counts, wrote \texttt{anc/check\_claims.py}
and added citations. A Claude Code session (Claude Opus~5.5) prepared
version~1.2: it rebased every count, table and example on dataset 1.15 and
SDS~v3.0, refreshed the credits and the bibliography, and rewrote the title
and abstract to name the versions surveyed. A later Claude referee session
(Claude Fable~5.2) rederived the proofs of Sections 1 to 3,
recounted the numbers and listed required fixes; a Claude Code session (Claude Opus~5.6)
prepared version~1.3 by applying them. They concern credit, dates and the
bibliography. A Claude session (Claude Fable~5.2) read version~1.3 and listed four small
fixes, and a Claude Code session (Claude Opus~5.6) prepared version~1.4 by applying them. They
concern this statement, one credit and the state of Gordon's table on 22 December 2026.
An OpenAI GPT referee (requested configuration GPT~6.2 Sol, high reasoning effort), on
24 December 2026, read version~1.3, rederived the arguments, recounted the cited data and
Gordon snapshots, compiled the package, and listed further corrections; these reviews are by
AI systems. A Claude Code session (Claude Opus~5.6) prepared version~1.5 by applying them to
version~1.4. The proofs are those of version~1.1, except for one sentence each in the proofs of
Theorems~\ref{thm:survey-singer-pair} and~\ref{thm:crit-pulse}, reworded in version~1.5 for the
cases \(q=2\) and \(m=1\). On 29 December 2026 a Claude referee session (Claude Opus~5.5)
read version~1.5, recounted its numbers from the dataset files and Gordon's snapshots with its
own program and listed further corrections, a second Claude session (Claude Opus~5.5) read it
for exposition, and a Claude session (Claude Opus~5.5) compared the results of Kishan Kumar's
public pages with the table. A Claude Code session (Claude Opus~5.5) prepared version~1.6 from
these reviews: a new abstract, an introduction and Table~\ref{tab:glance}, credit and citation
corrections, and the outcome of the Kumar comparison. No theorem statement, proof, table cell
or census count of version~1.5 changed. The dataset's AI-use statement \cite{Dataset}
records how Anthropic Claude and OpenAI GPT systems produced the
underlying searches, proofs, programs, referee reports, formalizations
and release text. This article reports mathematical arguments and
identifies which finite assertions rest on a computation, a Lean
declaration or a repository record. Reported checks are software
runs or AI reviews. The article is released under the
Creative Commons Attribution 4.0 licence (CC BY 4.0).

\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}